\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array}
\usepackage{microtype}
\usepackage{placeins}
\usepackage{xcolor}
\usepackage[colorlinks=true,allcolors=blue!55!black]{hyperref}
\hypersetup{pdftitle={The no-show paradox with eight voters},pdfauthor={Henry Eckersley}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\CW}{\mathrm{CW}}
\newcommand{\TV}{\mathrm{TV}}
\title{The no-show paradox with eight voters\thanks{I used ChatGPT for the searches, calculations, proofs and first drafts, and Claude Opus 5.6 to write the Lean file, check the main proof with separate code and edit the manuscript.}}
\author{Henry Eckersley\thanks{Midtown High School, Atlanta. ORCID: \href{https://orcid.org/0009-0006-7464-2307}{0009-0006-7464-2307}.}}
\date{December 2026}
\begin{document}
\maketitle
\begin{abstract}
A voting rule has the no-show paradox if a voter can get a better result by staying home. Moulin proved that this happens to every rule that always elects the Condorcet winner, the alternative that beats each of the others head to head, once there are four alternatives and enough voters. We show that eight voters are enough when there are six alternatives. The proof compares 22 small elections and can be followed by hand. It extends to rules that choose at random: if the rule misses a Condorcet winner with probability at most $\delta$, and joining never lowers a voter's chance of getting one of their first $k$ choices by more than $\varepsilon$, for any $k$, then $6\delta+21\varepsilon\geq1$. This bound is exact when voters use only the seven rankings that appear in the proof. A rule on those rankings that sees who wins each pairwise contest, but not by how much, must have $\varepsilon\geq2/11$ if $\delta=0$, compared with $1/21$ when the margins are known. For all rankings of six alternatives and up to eleven voters, we give rules that reach every pair with $6\delta+11\varepsilon\geq2$.
\end{abstract}

\section{Introduction}
Nine voters choose among $a$, $b$ and $c$ with a runoff. The alternative with the fewest first choices is dropped, and the majority decides between the other two. Two voters have the ranking \texttt{abc}, best first, three have \texttt{bca}, and four have \texttt{cab}. So $a$ is dropped, its two voters move to $b$, and $b$ beats $c$ by five votes to four.

Now suppose two more voters turn up, both with the ranking \texttt{abc}. This time $b$ has the fewest first choices. Its three voters move to $c$, which beats $a$ by seven to four. The two new voters rank $c$ last. If they had stayed home, their second choice would have won.

This is called the no-show paradox. A rule that avoids it is said to satisfy \emph{participation}: nobody is ever worse off for having voted. Some rules do satisfy it. If every ballot gives points by position, with no fewer points for a higher position, the highest total wins, and ties are broken by a fixed order, then an extra ballot never hurts the person who casts it. But point systems can fail a different test. An alternative is the \emph{Condorcet winner} if, against each other alternative separately, more voters prefer it than prefer the other one. There may be no such alternative, because majorities can run in a cycle. When there is one, it is hard to defend electing anything else, yet a point system sometimes does. A rule that always elects the Condorcet winner when there is one is called a \emph{Condorcet extension}.

Can a rule pass both tests? With three alternatives it can. One rule that does, called maximin, elects the alternative whose worst pairwise defeat is smallest, with ties broken by a fixed order \cite{moulin}. Brandt, Dong and Peters \cite{bdp} proved that any other rule that passes both, and gives the same result when every ballot is doubled, only breaks maximin's ties differently. With four alternatives and 25 potential voters, Moulin \cite{moulin} proved that no rule can pass both. That leaves the question of how small an election can be before the two tests conflict. A committee or a hiring panel may have fewer than ten members, so the size matters. Table~\ref{tab:known} shows what is known.

\begin{table}[!ht]
\centering\small
\begin{tabular}{ccl}\toprule
Alternatives & Voters that are enough & Source\\\midrule
4 & 25 & Moulin \cite{moulin}\\
4 & 12 & Brandt, Geist and Peters \cite{bgp}; 11 are not enough\\
5 & 9 & Sunil \cite{sunil}; 6 are not enough\\
6 & 8 & Theorem~\ref{thm:lower}\\\bottomrule
\end{tabular}
\caption{Numbers of potential voters at which participation and Condorcet extension conflict.}\label{tab:known}
\end{table}

We do not know whether seven voters are already enough with six alternatives.

Our proof starts from six elections in which the Condorcet winner fixes the result. Voters then join or leave one at a time. Each move limits what the rule can do next, and after 21 moves nothing is left for it to choose. Section~\ref{sec:lower} goes through all of them.

\subsection{How large the conflict is}
A rule could try to escape by using chance, or by breaking each condition only slightly. To cover this, we let the rule return a lottery and measure how badly it fails. Its \emph{Condorcet deficit} $\delta$ is the largest probability with which it passes over a Condorcet winner. Its \emph{participation deficit} $\varepsilon$ is the largest amount by which a voter, by joining, lowers the probability of getting one of their first $k$ choices, for some $k$. Theorem~\ref{thm:lower} says that $6\delta+21\varepsilon\geq1$, so the two deficits cannot both be close to zero.

The proof uses only seven different rankings. For elections in which every ballot is one of these seven, Theorem~\ref{thm:restricted} shows that the inequality describes exactly what is possible. Section~\ref{sec:majoritarian} asks what happens if the rule is told who wins each pairwise contest but not the margin. The conflict becomes larger, and we find the exact region for this case too. The last part of the paper gives rules for all rankings of six alternatives. There the exact answer is still open.

\subsection{Related work}
Brandt, Geist and Peters \cite{bgp} also have separate results for rules that use chance. There are several ways to define participation for lotteries, compared by Brandl, Brandt and Hofbauer \cite{bbh}, and ours is the one based on strong stochastic dominance. The same authors studied participation for rules based on majorities \cite{partlott}. Mennle and Seuken \cite{ms} used similar methods to measure trade-offs for random mechanisms, with strategyproofness in place of participation.

\section{Model}\label{sec:model}
Let $A$ be a set of $m$ alternatives and let $N^*$ be a pool of $n$ potential voters, some of whom may stay home. A \emph{profile} $P$ lists the ranking of each voter who takes part, and at least one voter must. Rankings are strict, with no ties. A rule assigns to each profile a lottery $p_P\in\Delta(A)$, that is, a probability for each alternative. A rule without chance is the special case in which one alternative has probability one. For $B\subseteq A$ we write $p_P(B)=\sum_{a\in B}p_P(a)$. The rule may treat voters differently, so two profiles with the same ballots cast by different people can have different results.

Let $M_P(a,b)$ be the number of voters who prefer $a$ to $b$ minus the number who prefer $b$ to $a$. This is the \emph{margin} of $a$ over $b$. An alternative $c$ is the strict Condorcet winner, written $\CW(P)$, if $M_P(c,b)>0$ for every $b\ne c$.

An arrow $Q\to P$ means that one voter, whose ranking is $r$, joins $Q$ to produce $P$. Write $B_k(r)$ for that voter's first $k$ alternatives, where $1\leq k<m$. The two deficits of a rule are
\begin{align*}
\delta(p)&=\max_{P:\,\CW(P)\text{ exists}}[1-p_P(\CW(P))],\\
\varepsilon(p)&=\max\left(0,\max_{Q\to P,\,k}[p_Q(B_k(r))-p_P(B_k(r))]\right).
\end{align*}
If there are no additions in the domain, $\varepsilon(p)=0$. A rule is a Condorcet extension exactly when $\delta(p)=0$, and it satisfies participation exactly when $\varepsilon(p)=0$. In the inequalities below, $\delta$ and $\varepsilon$ are nonnegative upper bounds for the deficits of a rule.

The participation deficit can also be read as a loss of utility. Give the joining voter a utility for each alternative, between 0 and 1 and in the same order as the ranking. If that ranking is $a_1\succ\cdots\succ a_m$, the expected utility lost by joining is
\[
\sum_{k=1}^{m-1}(u(a_k)-u(a_{k+1}))[p_Q(B_k(r))-p_P(B_k(r))],
\]
where $a_1\succ\cdots\succ a_m$ is $r$. The differences $u(a_k)-u(a_{k+1})$ are nonnegative and add up to at most one, so the loss is never more than the largest positive difference in brackets. It can be made as close to that as we like, by choosing utilities near one on the first $k$ alternatives and near zero on the rest. So $\varepsilon(p)$ is the most expected utility that any voter can lose by voting.

For unrestricted rankings, let $\mathcal F(n,m)$ be the set of pairs of nonnegative bounds that some rule meets with $n$ potential voters and $m$ alternatives. Let $E(n,m)=\min\{\varepsilon:(0,\varepsilon)\in\mathcal F(n,m)\}$ be the least participation deficit of a Condorcet extension. The minimum exists because there are finitely many profiles and the set of lotteries on each is compact. If we choose between two rules at random, the deficits are at most the corresponding averages, so $\mathcal F(n,m)$ is convex. It is also upward closed, since a bound may be larger than the actual deficit.

\section{Eight voters are enough}\label{sec:lower}
\begin{theorem}\label{thm:lower}
For every $n\geq8$ and $m\geq6$, every lottery-valued voting rule satisfies
\[
6\delta+21\varepsilon\geq1.
\]
In particular no deterministic Condorcet extension can satisfy participation on these domains.
\end{theorem}

The proof uses the 22 profiles in Table~\ref{tab:profiles}. They have eight named voters, $v_1$ to $v_8$, and six of them have a strict Condorcet winner. Table~\ref{tab:edges} lists 21 ways to go from one profile to another by adding a single voter. We first give the argument for rules that do not use chance, which is easier to follow, and then the one for lotteries.

\subsection{Without chance}
Suppose a rule always picks one alternative, elects every strict Condorcet winner and satisfies participation. Let $x_i$ be its choice at profile $i$. We use participation in this form: if a voter joins and the old choice was among that voter's first $k$ alternatives, then so is the new one. Turned around, if the new choice is not among the first $k$, then neither was the old one.

\emph{Step 1: $x_1$ is $e$ or $f$.} At profile 7 the Condorcet winner is $a$, so $x_7=a$. Voter 6 joins with the ranking \texttt{eadbcf} to give profile 5, so $x_5\in\{e,a\}$. Voters 8 and 7 join next, both with \texttt{feadcb}, to give profiles 2 and 1. So $x_2$ and $x_1$ are in $\{f,e,a\}$. But $e$ is the Condorcet winner at profile 3, and voter 4 joins it with \texttt{dbcfea} to give profile 1. That voter ranks $a$ last and $e$ above it, so $x_1\neq a$.

\emph{Step 2: $x_6$ is $e$ or $f$.} Voter 1 joins profile 4 with \texttt{abcdef} to give profile 1. If $x_4$ were one of $a,b,c,d$, then $x_1$ would be too, which contradicts Step 1. So $x_4\in\{e,f\}$. Voter 2 joins profile 6 with the same ranking to give profile 4, so $x_6\in\{e,f\}$ for the same reason.

\emph{Step 3: $x_8$ is $c$ or $f$.} Voter 1 joins profile 6 with \texttt{cfedba} to give profile 8, so $x_8\in\{c,f,e\}$. The Condorcet winner at profile 11 is $f$. Voters 5 and 4 join it with \texttt{dbcfea} to give profiles 9 and 8, so $x_9$ and $x_8$ are in $\{d,b,c,f\}$.

\emph{Step 4: $x_{13}$ is $b$, $c$ or $f$.} Voter 3 joins profile 10 with \texttt{aebdfc} to give profile 8. Since $x_8$ is one of that voter's last two choices, so is $x_{10}$, and $x_{10}\in\{c,f\}$. Voters 2 and 3 then join profile 10 with \texttt{bcfdea} to give profiles 12 and 13. So $x_{12}$ and $x_{13}$ are in $\{b,c,f\}$.

\emph{Step 5: $x_{13}$ is $f$.} The Condorcet winner at profile 22 is $b$. Voters 5 and 4 join it with \texttt{dbcfea} to give profiles 21 and 19, so $x_{19}\in\{d,b\}$. Voter 6 joins with \texttt{eadbcf} to give profile 17, so $x_{17}\in\{e,a,d,b\}$. Profile 17 can also be reached from profile 20, where $d$ is the Condorcet winner, when voter 1 joins with \texttt{cfedba}. So $x_{17}\in\{c,f,e,d\}$, which leaves $e$ and $d$. Voters 8 and 7 now join with \texttt{feadcb} to give profiles 15 and 13, so $x_{13}\in\{f,e,a,d\}$. By Step 4, it must be $f$.

\emph{Step 6: a contradiction.} The Condorcet winner at profile 18 is $c$. Voters 5 and 4 join it with \texttt{dbcfea} to give profiles 16 and 14, so $x_{14}\in\{d,b,c\}$. Voter 6 joins with \texttt{eadbcf} to give profile 13. That voter ranks $f$ last, and $x_{14}$ is not $f$, so $x_{13}$ is not $f$ either. This contradicts Step 5, so no such rule exists.

\subsection{With lotteries}
\begin{proof}[Proof of Theorem~\ref{thm:lower}]
The steps above used all 21 additions and all six Condorcet winners. For lotteries we add up the corresponding inequalities. For example, at profile 7 the winner $a$ has probability at least $1-\delta$. It is among the first two choices of voter 6, who joins to give profile 5, so
\[
p_5(\{e,a\})\geq p_7(\{e,a\})-\varepsilon\geq1-\delta-\varepsilon.
\]

For each addition $s\to b$ in Table~\ref{tab:edges} and its prefix $B$, let $g_{sb}=p_s(B)-p_b(B)$. This is at most $\varepsilon$. At a profile $i$ with strict winner $c_i$, let $d_i=1-p_i(c_i)$, which is at most $\delta$. Adding the 21 terms of the first kind and the six of the second gives
\[
\sum g_{sb}+\sum d_i=6+\sum_{i,a}h_{ia}p_i(a),
\]
where the $h_{ia}$ are integers. To find them, take each addition and each alternative in its prefix, and add one at profile $s$ and subtract one at profile $b$. Then subtract one for each strict winner at its own profile. A lottery at profile $i$ gives $\sum_a h_{ia}p_i(a)$ a value at least as large as the smallest entry in row $i$ of $h$. Table~\ref{tab:minima} lists the smallest entries that are not zero, and their sum is $-5$. Therefore
\[
6\delta+21\varepsilon\geq\sum g_{sb}+\sum d_i\geq6-5=1.
\]

If there are more than eight potential voters, let the others stay home. If there are more than six alternatives, pick one of the six and replace it in every ballot by a block, with the original alternative first and the new ones after it in a fixed order. Each prefix in Table~\ref{tab:edges} then contains the whole block or none of it. Given a lottery on the larger set, move the probability of the block to the original alternative. This does not change any of the prefix probabilities. A strict winner stays a strict winner, because if it is the alternative that was replaced, it comes first in its block. So the 27 inequalities still hold and the same sum gives the bound.
\end{proof}
\begin{table}[!ht]
\centering\footnotesize\setlength{\tabcolsep}{4pt}
\begin{tabular}{r*{8}{>{\ttfamily}c}c}\toprule
$P$&$v_1$&$v_2$&$v_3$&$v_4$&$v_5$&$v_6$&$v_7$&$v_8$&CW\\\midrule
1 & abcdef & abcdef & aebdfc & dbcfea & dbcfea & eadbcf & feadcb & feadcb & -- \\
2 & abcdef & abcdef & aebdfc & dbcfea & dbcfea & eadbcf & -- & feadcb & -- \\
3 & abcdef & abcdef & aebdfc & -- & dbcfea & eadbcf & feadcb & feadcb & e \\
4 & -- & abcdef & aebdfc & dbcfea & dbcfea & eadbcf & feadcb & feadcb & -- \\
5 & abcdef & abcdef & aebdfc & dbcfea & dbcfea & eadbcf & -- & -- & -- \\
6 & -- & -- & aebdfc & dbcfea & dbcfea & eadbcf & feadcb & feadcb & -- \\
7 & abcdef & abcdef & aebdfc & dbcfea & dbcfea & -- & -- & -- & a \\
8 & cfedba & -- & aebdfc & dbcfea & dbcfea & eadbcf & feadcb & feadcb & -- \\
9 & cfedba & -- & aebdfc & -- & dbcfea & eadbcf & feadcb & feadcb & -- \\
10 & cfedba & -- & -- & dbcfea & dbcfea & eadbcf & feadcb & feadcb & -- \\
11 & cfedba & -- & aebdfc & -- & -- & eadbcf & feadcb & feadcb & f \\
12 & cfedba & bcfdea & -- & dbcfea & dbcfea & eadbcf & feadcb & feadcb & -- \\
13 & cfedba & bcfdea & bcfdea & dbcfea & dbcfea & eadbcf & feadcb & feadcb & -- \\
14 & cfedba & bcfdea & bcfdea & dbcfea & dbcfea & -- & feadcb & feadcb & -- \\
15 & cfedba & bcfdea & bcfdea & dbcfea & dbcfea & eadbcf & -- & feadcb & -- \\
16 & cfedba & bcfdea & bcfdea & -- & dbcfea & -- & feadcb & feadcb & -- \\
17 & cfedba & bcfdea & bcfdea & dbcfea & dbcfea & eadbcf & -- & -- & -- \\
18 & cfedba & bcfdea & bcfdea & -- & -- & -- & feadcb & feadcb & c \\
19 & cfedba & bcfdea & bcfdea & dbcfea & dbcfea & -- & -- & -- & -- \\
20 & -- & bcfdea & bcfdea & dbcfea & dbcfea & eadbcf & -- & -- & d \\
21 & cfedba & bcfdea & bcfdea & -- & dbcfea & -- & -- & -- & -- \\
22 & cfedba & bcfdea & bcfdea & -- & -- & -- & -- & -- & b \\
\bottomrule\end{tabular}
\caption{The 22 profiles, with rankings written best first. A dash means that the voter stays home, and CW is the strict Condorcet winner.}\label{tab:profiles}
\end{table}
\begin{table}[!ht]
\centering\footnotesize
\begin{tabular}{rrrrl@{\hspace{1.5em}}rrrrl}\toprule
$s$&$b$&$v$&$k$&Prefix&$s$&$b$&$v$&$k$&Prefix\\\midrule
7 & 5 & 6 & 2 & ea & 6 & 4 & 2 & 4 & abcd \\
5 & 2 & 8 & 3 & fea & 6 & 8 & 1 & 3 & cfe \\
2 & 1 & 7 & 3 & fea & 9 & 8 & 4 & 4 & dbcf \\
3 & 1 & 4 & 5 & dbcfe & 11 & 9 & 5 & 4 & dbcf \\
19 & 17 & 6 & 4 & eadb & 10 & 12 & 2 & 3 & bcf \\
14 & 13 & 6 & 5 & eadbc & 10 & 8 & 3 & 4 & aebd \\
15 & 13 & 7 & 4 & fead & 22 & 21 & 5 & 2 & db \\
17 & 15 & 8 & 4 & fead & 18 & 16 & 5 & 3 & dbc \\
20 & 17 & 1 & 4 & cfed & 16 & 14 & 4 & 3 & dbc \\
12 & 13 & 3 & 3 & bcf & 21 & 19 & 4 & 2 & db \\
4 & 1 & 1 & 4 & abcd &  &  &  &  &  \\
\bottomrule\end{tabular}
\caption{The 21 additions. Voter $v$ joins profile $s$ to give profile $b$, and the prefix is the set of that voter's first $k$ choices.}\label{tab:edges}
\end{table}
\begin{table}[!ht]
\centering\small
\begin{tabular}{r|rrrrrr}\toprule
Profile &1&6&8&10&13&17\\\midrule
$\min_a h_{ia}$&$-2$&$1$&$-2$&$1$&$-2$&$-1$\\\bottomrule
\end{tabular}
\caption{Smallest entries of the rows of $h$. The rows not shown have minimum zero.}\label{tab:minima}
\end{table}
\FloatBarrier
\section{The exact bound on seven rankings}\label{sec:restricted}
The proof used only seven rankings. Is the bound in Theorem~\ref{thm:lower} the best possible when those are the only ballots allowed? In this section we show that it is. Let $R$ be the set of these rankings:
\begin{center}\small\texttt{abcdef, aebdfc, bcfdea, cfedba, dbcfea, eadbcf, feadcb}.\end{center}
A rule is \emph{anonymous} if it only counts how many voters cast each ranking. On $R$, an anonymous profile is therefore a list of seven nonnegative integers. If their sum is between one and eight, there are $\binom{15}{7}-1=6,434$ possible lists. We found two rules on all of them by computer, each given as a table of lotteries with rational probabilities. The first always elects the strict Condorcet winner and has participation deficit $1/21$, with denominator 63. The second satisfies participation and has Condorcet deficit $1/6$, with denominator 60,000. A program checked each table in exact arithmetic, covering 3,070 Condorcet conditions and 120,085 comparisons of prefixes.
\begin{theorem}\label{thm:restricted}
For profiles with up to eight ballots drawn from $R$, the attainable nonnegative deficit-bound region, with or without anonymity, is exactly
\[
6\delta+21\varepsilon\geq1.
\]
\end{theorem}
\begin{proof}
The inequality is necessary by Theorem~\ref{thm:lower}, since every ballot in Table~\ref{tab:profiles} belongs to $R$. The two tables above reach the two ends of the line $6\delta+21\varepsilon=1$. Choosing between them at random reaches every point in between, and larger bounds are met by the same rules. Both rules are anonymous, so allowing rules that treat voters differently does not change the region.
\end{proof}

On $R$, a rule does not need to see the ballots at all. Seven of the pairwise margins are enough to work out how many voters cast each ranking, however many voters there are.
\begin{theorem}\label{thm:margins}
Let $c_1,\ldots,c_7$ be the ballot counts in the displayed order of $R$, and let $M_{ab}=M_P(a,b)$. Then
\begin{align*}
2c_1&=M_{ab}+M_{ce},&2c_2&=M_{ae}-M_{af}+M_{bc}-M_{be},\\
2c_3&=M_{bc}-M_{df},&2c_4&=M_{ce}-M_{be},\\
2c_5&=M_{df}-M_{af},&2c_6&=M_{af}-M_{ae},\\
2c_7&=M_{ab}-M_{af}.&&
\end{align*}
Consequently, the exact region in Theorem~\ref{thm:restricted} is also attainable by anonymous rules that depend only on the full pairwise majority-margin matrix.
\end{theorem}
\begin{proof}
Form a matrix with one column for each ranking in $R$ and one row for each of the pairs $ab,ae,af,bc,be,ce,df$. An entry is $1$ when the ranking places the first alternative above the second, and $-1$ otherwise. This $7\times7$ matrix has determinant 64. Multiplying its inverse by the vector of the seven observed margins gives the count identities above. So every anonymous rule on $R$ can be written as a function of those margins.
\end{proof}
\section{Knowing who wins but not by how much}\label{sec:majoritarian}
Many voting rules look only at which alternative wins each pairwise contest. Such a rule is called \emph{majoritarian}. It is told whether each margin is positive, negative or zero, but not how large it is. On $R$ the 6,434 lists of ballot counts then give only 520 different sign matrices, of which 41 have a strict Condorcet winner. Different lists can have the same signs, so the formulas of Theorem~\ref{thm:margins} no longer help, and the two conditions are harder to satisfy together.

\begin{theorem}\label{thm:sign}
For majoritarian rules on the seven-ranking domain $R$ with up to eight voters, the attainable deficit bounds are precisely the nonnegative pairs satisfying
\begin{align*}
5\delta+11\varepsilon&\geq2,\\
13\delta+34\varepsilon&\geq6,\\
2\delta+6\varepsilon&\geq1.
\end{align*}
Each inequality remains necessary on the unrestricted six-alternative domain with at least eight potential voters.
\end{theorem}
\begin{proof}
A majoritarian rule has one lottery $z_S$ for each of the 520 sign matrices $S$. The inequalities comprise nonnegativity and total mass one for each lottery, the strict-winner constraints, and the participation constraints induced by additions between count vectors in $R$. We discard duplicate constraints and take nonnegative rational combinations of those remaining. Write $D$ for the sum of the Condorcet multipliers and $T$ for the participation multipliers. After collecting coefficients of each $z_S(a)$, call the resulting coefficient $H_{Sa}$. A lottery puts expected weight at least $\min_aH_{Sa}$ on its row, so the sums give
\[
D\delta+T\varepsilon\geq D+\sum_S\min_{a\in A}H_{Sa}.
\]
The certificate file \texttt{verification/sign\_frontier.json} gives all the rational multipliers. Clearing their denominators produces the following totals.
\begin{center}
\begin{tabular}{rrrrr}\toprule
Terms & $D$ & $T$ & $\sum_S\min_a H_{Sa}$ & Right-hand side\\\midrule
16 & 5 & 11 & $-3$ & 2\\
30 & 13 & 34 & $-7$ & 6\\
36 & 10 & 30 & $-5$ & 5\\\bottomrule
\end{tabular}
\end{center}
Dividing the last row by five gives the third inequality in the theorem. All constraints used in these sums arise from profiles in $R$ or from actual one-voter additions between them. Such profiles are also allowed in the unrestricted domain, so every unrestricted majoritarian rule must satisfy the three lower bounds.

For sufficiency on $R$, it is enough to construct rules at the four vertices of the lower boundary. The rational tables have the following deficits and common denominators:
\begin{center}
\begin{tabular}{ccc}\toprule
$\delta$ & $\varepsilon$ & Common denominator\\\midrule
$0$ & $2/11$ & 66\\
$2/27$ & $4/27$ & 162\\
$1/5$ & $1/10$ & 40\\
$1/2$ & $0$ & 4\\\bottomrule
\end{tabular}
\end{center}
For each row the corresponding 520 lotteries satisfy every Condorcet inequality and all 120,085 prefix comparisons, as checked by integer arithmetic. Mixing two tables for adjacent vertices gives the line segment joining their deficit bounds. Since larger bounds remain admissible for the same rule, these four constructions cover the region stated in the theorem.
\end{proof}

The ends of the two regions show what the margins are worth. A Condorcet extension that sees the margins can have $\varepsilon=1/21$, while one that sees only the signs needs $\varepsilon\geq2/11$. If participation has to hold exactly, the least Condorcet deficits are $1/6$ with margins and $1/2$ with signs. These numbers are for eight voters and the seven rankings in $R$. We do not know the exact values when all rankings are allowed.

\section{Rules for all rankings}
The tables in Section~\ref{sec:restricted} say nothing about ballots outside $R$, and there are $6!$ possible rankings. We now build rules that work for all of them. The idea is to combine two rules, one good at each condition. The first, $q$, satisfies participation and has Condorcet deficit at most $\alpha$. The second, $h$, is a Condorcet extension with participation deficit at most $\beta$. We also need $h$ to cause no participation loss when a voter joins and there is a strict Condorcet winner before or after. The combined rule uses more of $h$ when there is a strict Condorcet winner and less when there is not.
\begin{lemma}\label{lem:repair}
Given such $q,h$ and $\alpha,\beta>0$, any nonnegative bounds satisfying
\[
\delta+(1+\alpha/\beta)\varepsilon\geq\alpha
\]
are attainable.
\end{lemma}
\begin{proof}
Take $0\leq\delta\leq\alpha$ and put $\lambda=1-\delta/\alpha$ and $t=\lambda\alpha/(\alpha+\beta)$. Where a strict Condorcet winner exists, the proposed lottery is $(1-\lambda)q+\lambda h$. At every other profile it is $(1-t)q+th$. The rule $h$ elects any strict winner with probability one, while $q$ assigns it probability at least $1-\alpha$. The new lottery therefore assigns the winner at least $1-(1-\lambda)\alpha=1-\delta$.

Now suppose a voter joins. When neither profile has a strict winner, both lotteries use weight $t$ on $h$, and the prefix loss is at most $t\beta$, because $q$ satisfies participation. When both profiles have a strict winner, the weight is $\lambda$ and the assumption on $h$ makes the loss zero. For an addition with only one strict-winner endpoint, split the two mixtures into weights $1-\lambda$, $t$ and $\lambda-t$. The first weight compares $q$ with $q$, and the second compares $h$ with $h$; neither has a positive prefix deficit on this edge. The remaining comparison is between the point mass placed by $h$ on the strict winner and the lottery of $q$ at the other endpoint. Under $q$ that winner already has probability at least $1-\alpha$, so this comparison changes the probability of any prefix by at most $\alpha$. The total loss is thus bounded by $(\lambda-t)\alpha=t\beta=(\alpha-\delta)/(1+\alpha/\beta)$. If $\delta\geq\alpha$, the original rule $q$ meets both bounds.
\end{proof}
\subsection{The second rule}
We define $h$ separately for even and odd numbers of participating voters. At an even profile, set $W(P)=\{a:M_P(a,b)\geq0\ \forall b\}$. If this weak Condorcet set is nonempty, $h$ is uniform on $W(P)$; if it is empty, $h$ is uniform on $A$. At an odd profile, every pairwise margin is nonzero and determines a strict tournament $T$. The rule elects the Condorcet winner when the tournament has one. Otherwise, it uses a lottery $z_T$ chosen to satisfy
\begin{align}
\sum_{b:\,a\to b} z_T(b)&\leq\tfrac25 \quad\text{for every }a,\label{eq:out}\\
\TV(z_T,U_A)&\leq\tfrac25.\label{eq:tv}
\end{align}
Here $a\to b$ means that $a$ defeats $b$ in $T$, $U_A$ is the uniform lottery, and $\TV$ is the total variation distance, the largest difference between the probabilities that two lotteries give to the same set. The first condition says that no alternative defeats a set with probability more than $2/5$. We use it when $W(P)$ is nonempty at the even profile, and the second when it is empty. Up to relabelling there are 56 tournaments on six alternatives, and Appendix~\ref{app:tournaments} lists a lottery for each.
\begin{lemma}\label{lem:aux}
The rule $h$ is strictly Condorcet consistent, has no participation deficit on an edge incident to a strict Condorcet profile, and has deficit at most $2/5$ on every other edge.
\end{lemma}
\begin{proof}
The definition elects every strict Condorcet winner. Suppose first that a participation edge has a strict-winner endpoint. If the even profile has strict winner $c$, all its winning margins are at least two; a single addition or deletion leaves $c$ strictly ahead of every other alternative. Both lotteries are consequently the point mass at $c$. If only the odd profile has strict winner $c$, the even profile has $c$ in its weak Condorcet set $W$. Any two members of $W$ tie, since each has a nonnegative margin against the other. The joining voter's ranking therefore places $c$ either above every other member of $W$ or below all of them, according to the direction of the edge. Moving between the uniform lottery on $W$ and the point mass at $c$ gives no participation loss.

Now suppose neither endpoint has a strict winner. Fix one of the joining voter's prefixes $B$, and let $W$ be the weak Condorcet set at the even endpoint. First take the case in which this endpoint has fewer voters and $W$ is nonempty. If $W\cap B$ contains $w$, the joining ballot makes $w$ defeat every alternative outside $B$ at the odd profile. By \eqref{eq:out}, the odd lottery gives $A\setminus B$ probability at most $2/5$. Since the even lottery gives $B$ probability at most one, the loss is at most $2/5$. If $W\cap B$ is empty, the even lottery puts zero mass on $B$, so this prefix cannot have a positive loss.

If the even endpoint has more voters, choose $w\in W\setminus B$, provided that set is nonempty. The joining ballot then makes $w$ defeat each member of $B$ in the odd tournament. By \eqref{eq:out}, the odd lottery puts at most $2/5$ on $B$. If instead $W\subseteq B$, the even lottery assigns all its mass to $B$, which also prevents a loss greater than $2/5$. There is one case left: an empty weak Condorcet set at the even profile. Here the even lottery is $U_A$, and \eqref{eq:tv} bounds the difference from the odd lottery on any prefix by $2/5$.
\end{proof}
\subsection{The first rule and the bound}
Brandt, Geist and Peters \cite{bgp} found a Condorcet extension that satisfies participation for four alternatives and at most eleven voters. To get $q$, choose four of the six alternatives uniformly at random, delete the other two from every ballot, and apply their rule. This still satisfies participation, because it does so for each choice of four. If $c$ is the strict Condorcet winner in the original six-alternative profile, it remains the winner of every restricted profile whose subset contains $c$. Exactly $4/6$ of the four-element subsets contain a given alternative. Thus $q$ elects $c$ with probability at least $2/3$, giving $\alpha=1/3$.
\begin{theorem}\label{thm:upper}
For six alternatives and at most eleven potential voters, every nonnegative pair of bounds satisfying $6\delta+11\varepsilon\geq2$ is attainable. In particular, for eight potential voters,
\[
\boxed{\frac1{21}\leq E(8,6)\leq\frac2{11}.}
\]
\end{theorem}
\begin{proof}
For the rule $q$ above, $\alpha=1/3$. Lemma~\ref{lem:aux} supplies $h$ with $\beta=2/5$, including the required zero-loss property at strict-winner edges. Substitution into Lemma~\ref{lem:repair} gives $6\delta+11\varepsilon\geq2$ as a sufficient condition. The necessary bound $E(8,6)\geq1/21$ comes from Theorem~\ref{thm:lower}.
\end{proof}
\begin{center}
\begin{tabular}{lcc}\toprule
Unrestricted objective ($n=8,m=6$)&Necessary& Sufficient\\\midrule
$\delta=0$: participation deficit&$1/21$&$2/11$\\
$\delta=\varepsilon$: common deficit&$1/27$&$2/17$\\
$\varepsilon=0$: Condorcet deficit&$1/6$&$1/3$\\\bottomrule
\end{tabular}
\end{center}
The value $2/5$ cannot be reduced in \eqref{eq:out}. Take a regular tournament on five alternatives, so each defeats two others, and introduce a sixth alternative $b$ that loses to all five. For a lottery $z$, sum the outgoing probability masses over the original five alternatives. Each of their probabilities is counted twice, while $z(b)$ is counted five times. The sum is $2(1-z(b))+5z(b)\geq2$, and at least one of the five outgoing masses must be at least $2/5$. This calculation proves sharpness for condition \eqref{eq:out}; it does not establish that $2/5$ is the least possible participation deficit among all choices of the auxiliary rule.
\section{Open questions and files}
Two questions are left open. With six alternatives, are seven voters already enough for the conflict? And for eight voters and all rankings of six alternatives, where does the least participation deficit of a Condorcet extension lie between $1/21$ and $2/11$? The number $2/11$ also appeared in Section~\ref{sec:majoritarian}, but there it was the exact answer to a different question, about majoritarian rules on $R$.

The supplementary files contain the 22 profiles, the tables of lotteries, and programs that check the inequalities in integer arithmetic. They also show that each of the 27 conditions is needed: for each one, there is an assignment that satisfies the other 26. The rule of Brandt, Geist and Peters \cite{bgp} for four alternatives is not included. A Lean 4 file, \texttt{NoShow8.lean}, separately proves the result without chance for six alternatives and eight potential voters, using a different list of 17 profiles. It does not cover the lottery inequalities.

\appendix
\section{When the profiles form a tree}
Draw the 22 profiles as points and the 21 additions as edges. The result is a tree. On a tree, or more generally a forest, proofs without chance turn into bounds for lotteries automatically. The reason is that the lotteries at the points can be drawn together so that, on every edge, the joining voter ends up worse off with the smallest possible probability. We state this for a finite set $V$ of profiles and a set $\mathcal C$ of Condorcet conditions and participation edges. For a Condorcet condition at $i$, put $d_i(p)=1-p_i(c_i)$; for an edge $e$, let $d_e(p)$ be its largest positive prefix difference, or zero. A deterministic assignment chooses one alternative at every profile, giving $x\in A^V$. The coordinate $b_j(x)$ is one if condition $j$ is violated and zero otherwise. In particular, a participation edge is violated if its outcome after joining is worse for the joining voter.
\begin{theorem}\label{thm:forest}
If the undirected participation graph is a forest, the attainable componentwise deficit-bound region equals
\[
\operatorname{conv}\{b(x):x\in A^V\}+\mathbb R_{\geq0}^{\mathcal C}.
\]
\end{theorem}
\begin{proof}
Consider first an edge, with the alternatives numbered by the joining voter's order, rank 1 being best. Let $F$ be the cumulative rank distribution of the outcome $X$ before joining, and $G$ that of $Y$ after joining. Under any coupling, at least $F(k)-G(k)$ of the probability mass must move from ranks at most $k$ to ranks greater than $k$. Such a move is unfavorable to the voter, giving $\Pr(Y>X)\geq F(k)-G(k)$ for every $k$. Put $t=\max_k(F(k)-G(k))_+$, draw $U$ uniformly on $(0,1)$, and take $X=Q_F(U)$ and $Y=Q_G((U-t)\bmod1)$. When $U>t$ and $k=Q_F(U)$, the definition of $t$ gives $G(k)\geq F(k)-t\geq U-t$. Thus $Y\leq X$ except possibly on an interval of probability $t$. The coupling realizes the lower bound.

Root each component of the forest. Begin by drawing an outcome at the root according to its prescribed lottery. Along an edge from a parent to a child, draw the child's outcome conditional on the parent's, using the edge coupling just constructed. Continuing to the leaves defines a joint distribution with the required lottery at every vertex \cite{wj}. Conditional probabilities at zero-mass parent outcomes may be assigned arbitrarily. No edge is forced to give up its optimal coupling, because the graph has no cycles. Condorcet deficits depend only on the marginal at a vertex, so they are unchanged. The resulting distribution over deterministic assignments has expected violation vector $d(p)$.

In the other direction, take any distribution over deterministic assignments and use its marginals as the lotteries at the profiles. On an edge, the probability of a worse outcome under this coupling is an upper bound for each positive prefix difference. At a Condorcet profile, the probability of choosing another alternative is exactly the expected binary violation. Every convex combination of violation vectors therefore supplies attainable componentwise upper bounds, and increasing a bound does not destroy attainability.
\end{proof}
\begin{corollary}\label{cor:irreducible}
An infeasible forest of deterministic constraints satisfies $\sum_{j\in\mathcal C}d_j(p)\geq1$ for every lottery assignment. If every individual constraint can be dropped to obtain a satisfying assignment, the full componentwise feasible region is exactly $\{z\geq0:\sum_j z_j\geq1\}$.
\end{corollary}
\begin{proof}
No deterministic assignment satisfies all the conditions, so the sum of its binary violations is at least one. Theorem~\ref{thm:forest} gives the same inequality for lotteries. If deletion of condition $j$ leaves a feasible system, choose an assignment satisfying the other conditions. Since the original system is infeasible, that assignment violates $j$, and its violation vector is the $j$th unit vector. These unit vectors and their mixtures generate precisely the indicated region after taking upper bounds.
\end{proof}
For nonnegative weights $w_j$, the theorem implies
\[\sum_j w_jd_j(p)\geq\min_x\sum_j w_jb_j(x).\]
The right-hand minimum is computable by dynamic programming on each tree. Let $T_j(b)$ be the least violation cost in the subtree at $j$ when that vertex receives alternative $b$. If $i$ receives $a$, its child $j$ contributes $\min_b[T_j(b)+w_{ij}\ell_{ij}(a,b)]$, where $\ell_{ij}(a,b)$ is one when the edge violates participation and zero otherwise. Sum these terms over the children and add any Condorcet violation cost at $i$. The procedure examines at most $|A|^2$ outcome pairs per edge, giving running time $O(|V||A|^2)$. With a cycle, optimal couplings chosen separately on its edges need not have a common joint distribution, so the same argument no longer works.

For each of the 27 conditions in the proof of Theorem~\ref{thm:lower}, a deterministic assignment exists that violates that condition and satisfies the other 26. The supplementary files include the 27 assignments. Mix uniformly the 21 assignments corresponding to deleted participation edges. At each Condorcet profile the winner is always selected, while the violation probability on any participation edge is at most $1/21$. This gives $(\delta,\varepsilon)=(0,1/21)$ on this tree. Mixing the six assignments corresponding to deleted Condorcet conditions gives $(1/6,0)$. Further mixing supplies the segment between the two points. These assignments cover 22 profiles only; Theorem~\ref{thm:restricted} uses separate tables to give lotteries at every anonymous count vector on $R$.
\section{The tournament lotteries}\label{app:tournaments}
A strict tournament on six alternatives specifies the outcome of each of the $\binom62=15$ pairwise contests. There are therefore $2^{15}=32,768$ labelled tournaments. Order the pairs $(a,b)$ with $a<b$ lexicographically, and put a 1 in the corresponding bit when $a$ defeats $b$. The resulting integers have 56 isomorphism classes under relabelling. One representative of each class appears below, followed by six integer weights for its lottery, whose denominator is 60. The full class and orbit data are in \texttt{verification/odd\_lotteries.json}.

The Python checker relabels the 56 representatives and obtains each of the 32,768 labelled tournaments exactly once. It also verifies that the lotteries are invariant under tournament automorphisms, sum to one, elect strict Condorcet winners, and satisfy \eqref{eq:out}--\eqref{eq:tv}. The parity calculation uses a C++ program to check all $3^{15}=14,348,907$ even majority-sign matrices, whether or not any electorate realizes them. Adding one ballot breaks each zero margin according to the ballot's ranking; an even nonzero margin keeps its sign. The other joining rankings follow by relabelling. The programs check 28,697,814 directed transitions. Of these, 7,440,174 have a strict-winner endpoint and no participation loss. On the remaining transitions, the maximum loss is $24/60=2/5$.

The command \texttt{verify.sh} in the supplementary files runs the certificate, the rational endpoint tables, and the tournament verification using the data supplied alongside the manuscript.
\begin{center}\footnotesize\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{r|rrrrrr@{\hspace{1.2em}}r|rrrrrr}\toprule
$t$&$a$&$b$&$c$&$d$&$e$&$f$&$t$&$a$&$b$&$c$&$d$&$e$&$f$\\\midrule
0 & 0 & 0 & 0 & 0 & 0 & 60 & 89 & 18 & 6 & 6 & 12 & 0 & 18 \\
2 & 0 & 0 & 0 & 0 & 0 & 60 & 140 & 0 & 0 & 0 & 0 & 0 & 60 \\
4 & 0 & 0 & 0 & 0 & 0 & 60 & 144 & 12 & 12 & 0 & 0 & 12 & 24 \\
5 & 0 & 0 & 0 & 0 & 0 & 60 & 145 & 18 & 6 & 0 & 0 & 18 & 18 \\
8 & 0 & 0 & 0 & 0 & 0 & 60 & 146 & 12 & 12 & 0 & 0 & 12 & 24 \\
9 & 0 & 0 & 0 & 0 & 0 & 60 & 147 & 18 & 6 & 0 & 0 & 18 & 18 \\
10 & 0 & 0 & 0 & 0 & 0 & 60 & 148 & 12 & 12 & 0 & 0 & 12 & 24 \\
11 & 0 & 0 & 0 & 0 & 0 & 60 & 149 & 18 & 6 & 0 & 0 & 18 & 18 \\
12 & 0 & 0 & 0 & 0 & 0 & 60 & 150 & 21 & 18 & 3 & 0 & 3 & 15 \\
16 & 18 & 6 & 0 & 0 & 18 & 18 & 152 & 18 & 6 & 0 & 12 & 6 & 18 \\
17 & 18 & 6 & 0 & 0 & 18 & 18 & 153 & 24 & 0 & 0 & 12 & 12 & 12 \\
18 & 18 & 6 & 0 & 0 & 18 & 18 & 154 & 18 & 6 & 0 & 12 & 6 & 18 \\
19 & 18 & 6 & 0 & 0 & 18 & 18 & 156 & 18 & 6 & 12 & 0 & 6 & 18 \\
20 & 18 & 6 & 0 & 0 & 18 & 18 & 176 & 12 & 8 & 0 & 8 & 8 & 24 \\
21 & 18 & 6 & 0 & 0 & 18 & 18 & 177 & 18 & 6 & 0 & 0 & 18 & 18 \\
22 & 18 & 6 & 0 & 0 & 18 & 18 & 178 & 12 & 8 & 0 & 8 & 8 & 24 \\
23 & 18 & 6 & 0 & 0 & 18 & 18 & 179 & 18 & 6 & 0 & 0 & 18 & 18 \\
24 & 24 & 0 & 0 & 12 & 12 & 12 & 181 & 24 & 12 & 0 & 0 & 12 & 12 \\
25 & 24 & 0 & 0 & 12 & 12 & 12 & 280 & 12 & 12 & 0 & 12 & 12 & 12 \\
26 & 24 & 0 & 0 & 12 & 12 & 12 & 281 & 24 & 0 & 0 & 12 & 12 & 12 \\
28 & 24 & 0 & 12 & 0 & 12 & 12 & 282 & 12 & 12 & 0 & 12 & 12 & 12 \\
72 & 0 & 0 & 0 & 0 & 0 & 60 & 313 & 24 & 0 & 0 & 12 & 12 & 12 \\
73 & 0 & 0 & 0 & 0 & 0 & 60 & 314 & 12 & 12 & 0 & 12 & 12 & 12 \\
80 & 18 & 2 & 2 & 2 & 18 & 18 & 344 & 12 & 12 & 12 & 0 & 12 & 12 \\
81 & 18 & 6 & 0 & 0 & 18 & 18 & 345 & 18 & 6 & 6 & 12 & 6 & 12 \\
83 & 18 & 6 & 0 & 0 & 18 & 18 & 377 & 24 & 8 & 0 & 12 & 8 & 8 \\
87 & 18 & 2 & 2 & 2 & 18 & 18 & 408 & 4 & 16 & 4 & 16 & 4 & 16 \\
88 & 18 & 6 & 6 & 6 & 6 & 18 & 1332 & 2 & 18 & 2 & 2 & 18 & 18 \\
\bottomrule\end{tabular}\end{center}

\end{document}